\documentclass[11pt,letterpaper]{article}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,microtype,xcolor,hyperref}
\definecolor{ink}{RGB}{23,69,89}
\hypersetup{colorlinks=true,citecolor=ink,urlcolor=ink,linkcolor=ink,
pdftitle={Measurable selection and polynomial-time evaluation of improving Markov policies},
pdfauthor={Christopher D. Long}}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}
\newcommand{\1}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\pf}{\textit{Proof.}\enspace}
\newcommand{\qed}{\unskip\nobreak\hfill$\square$\par}
\hypersetup{allcolors=blue!50!black}
\title{Measurable selection and polynomial-time\\evaluation of improving Markov policies}
\author{Christopher D. Long}
\date{24 December 2026}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\maketitle
\begin{abstract}
For a fixed number of states and semialgebraic menus of reward and transition pairs, we construct a deterministic Markov policy with two polynomial-time queries. Given a date in binary, one can compute the exact algebraic action and approximate the expected limiting reward to any prescribed number of bits. Menus can be nonclosed. The empirical rewards and state frequencies converge almost surely, and the expected limiting rewards increase weakly to the optimum with the restart date. A resolvent inequality certifies long blocks using a fixed number of variables. A separate measurable construction applies to analytic families of menus and gives Borel policies under a dense selection hypothesis.
\end{abstract}
\section{Two questions about a single policy}\label{sc1}
Hill \cite[Section 5]{Hill} asks for classes admitting good measurable strategies (Q3) and for efficient algorithms (Q4). We address average rewards on finite state spaces, allowing the model itself to range over an uncountable parameter space. We use the monotone improvement construction of \cite{Long}, giving the details needed for both extensions.

Let $S=\{1,\ldots,d\}$. At $i$ an action $(g,p)$ in a nonempty menu $A_i\subset[0,1]\times\Delta(S)$ pays $g$ and gives next-state law $p$. A rule consists of one such pair per state. A deterministic Markov policy is a sequence of rules $(g_s,R_s)_{s\ge0}$ with reward columns and stochastic matrices. Write $V$ for the supremum of the expected upper Ces\`aro average over arbitrary admissible policies, including randomized history-dependent ones with well-defined laws. We use countably additive probabilities.

From date $t$ and state $i$, write $A_{t,n}$ for the average of the next $n$ rewards starting at $t$, and $Z_{t,n}$ for the corresponding empirical state distribution. Our requirements for error $\varepsilon>0$ are
\begin{align}
 Z_{t,n}&\text{ converges},\qquad A_{t,n}\to U=\lim_{s\to\infty}V(X_s)
 \quad\text{almost surely},\label{path}\\
 V(i)-\varepsilon&\le W_t(i):=\E_{t,i}U\le W_{t+1}(i)\le V(i),
 \qquad W_t\to V.\label{order}
\end{align}
The expected lower average has the same optimal value. Goal frequencies use $g=\1_G(i)$. The ordering compares every fixed test state, including unreachable restarts.

\begin{theorem}[two polynomial-time queries]\label{t1} Fix $d$. Give the menus by quantifier-free Boolean formulas in the pair coordinates with densely encoded integer polynomials of total input bit length $L$. For $a\ge0$ there is a single deterministic policy satisfying \eqref{path}--\eqref{order} with $\varepsilon=2^{-a}$. Here $a,t,p$ are nonnegative integers. The following bounds hold in the bit model.
\begin{enumerate}
\item $V$ is computable exactly in polynomial time in $L$.
\item The action at $(t,i)$ is computable exactly in time polynomial in $L+a+\log(t+2)$.
\item The whole vector $W_t$ is computable to absolute error $2^{-p}$ in time polynomial in $L+a+p+\log(t+2)$ for integer $p\ge0$.
\end{enumerate}
Exact real outputs use integer polynomials and rational isolating intervals. The precision parameters count bits requested. In addition, a positive integer $B_*$ of magnitude polynomial in $L$ is computable in polynomial time such that
\[
 0\le V(i)-W_t(i)\le \tfrac43(t+1)^{-1/B_*}.
\]
\end{theorem}
This concerns restarts, without asserting a finite-horizon rate for empirical averages. The algorithm takes no policy oracle. Both queries refer to the same policy independently of query order and $p$.

\begin{theorem}[measurable families]\label{t2} Let $\theta$ range over a standard Borel space. Suppose the menus $A_i(\theta)$ have analytic graphs. There are universally measurable $V(\theta)$ and jointly universally measurable rules in $(\theta,\varepsilon,t,i)$ satisfying \eqref{path}--\eqref{order} for each model and tolerance. They can be taken Borel if each menu has a countable family of Borel selectors dense in each section, in particular for Borel graphs with $\sigma$-compact sections.

\end{theorem}
The parameter is observed and fixed throughout play. These results neither treat arbitrary dynamics on a Borel state space nor give a polynomial bound with variable $d$.

\section{Discounted limits}\label{sc2}
For $0<x<1$, put $q=1-x$. Let $v_x$ be the unique fixed point of the contraction
\[
 v_x(i)=\sup_{(g,p)\in A_i}\{xg+qpv_x\}.
\]
Choose any admissible rule $(b,H)$ with $0\le e=v_x-xb-qHv_x\le x^2\1$. Put $J=x(I-qH)^{-1}$. Take a simultaneous cluster point
\[
 (v_x,b,H,J)\to(u,r,P,M),\qquad x\downarrow0.
\]
Along the witnessing sequence retain a fixed support graph $E$ of $H$ and a fixed set $B=\{i:(u-Hu)_i>0\}$. This is possible by finiteness. The graph need not equal the support of $P$.

For every available pair, $pu\le u(i)$ by passage to the limit. Thus $u(X_s)$ is a bounded supermartingale with limit $U$. For any fixed discount $y$, the realized pair $(G_s,p_s)$ at date $s$ satisfies
\[
 G_s\le p_sv_y+y^{-1}(v_y(X_s)-p_sv_y).
\]
Replacing $p_sv_y$ by $v_y(X_{s+1})$ in averages changes them by $o(1)$ almost surely by the bounded martingale difference strong law. The conditional mean is taken after action selection. The difference term telescopes. Taking the countable sequence of discounts above gives $\limsup A_{t,n}\le U$ almost surely, since the bound for fixed $y$ is $U+\norm{v_y-u}$. In particular $V\le u$.

We have $MP=M$, $Mr=u$, $Mu=u$. Indeed $J=xI+qJH$ and $v_x=Jb+Je/x$ give the first two. Superharmonicity gives $Ju\le u$. Also $yr+(1-y)Pv_y\le v_y$ by continuity in the action pair. Multiply by $M$ to get $Mr\le Mv_y$, then take the limit.

Let $C$ be the union of row supports of $M$. Each row is an invariant distribution for $P$, so $C$ is a union of closed irreducible classes $K$. On $K$, $u$ is constant, say $u_K$, by $Pu\le u$ and propagation of a minimum. For the stationary law $\nu_K$, the same fixed-$y$ inequality gives $\nu_Kr\le u_K$. Since $Mr=Mu$, equality holds on every class used by any row, hence throughout $C$.

\section{Certifying a block without computing large powers}\label{sc3}
Let $d_i$ be the distance in $E$ to $B$. Put $s_i=d_i$ for finite distances and zero otherwise, and $D=\max_i s_i$. For $0<c\le1/4$ choose a witness $0<x\le c$ and an admissible rule $(b,H)$ on the retained sequence such that
\begin{equation}
 \norm{u-Ju}\le \frac{c}{8(D+1)},\qquad
 \norm{J\1_{C^c}}\le1/6,\qquad
 \|(b,H)-(r,P)\|_{\max}\le c .\label{test}
\end{equation}
Here the last norm is the largest absolute entry. This is possible by the limiting identities. Set $N=\lfloor1/x\rfloor$. Replace rows on $C$ by admissible pairs from later on the sequence, preserving $E,B$, with reward error and transition total variation from $(r,P)$ at most
\[
 \eta=\frac{cx}{2(D+1)}.
\]
Call the assembled rule $(g,Q)$. The discounted residual is needed to prove feasibility. Once the limit tuple is fixed, only the displayed tests, admissibility, the resolvent identity, the row replacement conditions and the two patterns are needed. In particular the witnesses may be chosen afresh for each $c$.

\textbf{Block bounds.} With $\tau_C$ the first visit, counting the initial date as zero,
\begin{equation}
 \min_i\Pr_i^Q(\tau_C<N)\ge1/2,\qquad
 0\le u-Q^j u\le c\1/(D+1)\quad(1\le j\le N).\label{block}
\end{equation}
Indeed $1/4\le q^N\le 2/3$, by $(1-x)^{1/x}\ge1/4$ for $x\le1/2$ and $Nx\ge1-x\ge3/4$. The geometric series gives
\[
 J\1_{C^c}(i)\ge(1-q^N)\Pr_i^H(\tau_C\ge N),\qquad
 u-Ju\ge q^N(u-H^Nu).
\]
Entry is unchanged by replacement. The chain using $P$ on $C$ and $H$ elsewhere loses no potential after entry and drops only nonnegative losses of the original chain. Its expected loss by $j\le N$ is at most $c/[2(D+1)]$. Replacing its rows by $Q$ costs at most $j\eta$ more by telescoping powers on functions in $[0,1]$. This proves \eqref{block}.

\textbf{Budget recursion.} Start with $b_1=a+2$ (the subscripted $b_k$ are integers). At block $k$ use $c_k=2^{-b_k}$ and the preceding tests. Put
\[
 \ell_k=u-Q_ku,\qquad
 m_k=\min_{i:d_i<\infty}(Q_k^{d_i}\ell_k)_i,
\]
with empty minimum one. This number is positive by shortest paths. Choose the least integer $h_k\ge b_k$ with
\[
 2^{-h_k}\le\min(x_k,m_k),\qquad b_{k+1}=h_k+2.
\]
Thus $2^{b_k}\le N_k\le2^{h_k}$ and
\begin{equation}
 \sum_{j\ge k}c_j\le4c_k/3,\qquad \sum_{j>k}c_j\le 2^{-h_k}/3<m_k.\label{tail}
\end{equation}
Set $T_0=0$, $T_k=T_{k-1}+N_k+D$. Use rule $k$ at state $i$ on dates
\[
 [T_{k-1}-s_i,T_k-s_i)\cap\N_0 .
\]
In the calendar block $[T_{k-1},T_k)$ the first $N_k$ dates are homogeneous. Only the final $D$ dates may mix rules $k$ and $k+1$.

\section{Why the certified policy improves}\label{sc4}
After any restart, \eqref{block} gives conditional probability at least $1/2$ of visiting $C$ in each full homogeneous interval. The probability of missing $j$ consecutive such intervals is at most $2^{-j}$, so visits recur almost surely. The expected number of transitions leaving a selected class, including moves to another selected class, is at most
\[
 \sum_k(N_k+2D)\eta_k\le\sum_k c_k<\infty .
\]
Indeed these are all possible dates for rule $k$, and $P$ cannot leave the class. Thus a single class $K$ eventually contains the trajectory.

The scheduled rows satisfy $R_s\to P$, $g_s\to r$. The bounded innovations $\1_{\{X_{s+1}=j\}}-R_s(X_s,j)$ have vanishing averages. Endpoint cancellation implies that every cluster point of $Z_{t,n}$ is invariant for $P$ and supported on the eventual class. It must equal $\nu_K$. This proves convergence of the averages to $\nu_Kr=u_K=U$ without conditioning transitions on future residence.

Consequently $W_t=\E_{t,\cdot}U=R_tW_{t+1}$ and
\[
 u(i)-W_t(i)=\E_{t,i}\sum_{s\ge t}(u-R_su)(X_s).
\]
Any suffix of the homogeneous part costs at most $c_k/(D+1)$ by \eqref{block}. During the last $D$ dates only states in $B$ lose potential. They still use $Q_k$, so each date costs at most the same bound. Therefore
\begin{equation}
 0\le u-W_t\le(4c_k/3)\1\quad(T_{k-1}\le t<T_k).\label{error}
\end{equation}
This identifies $u=V$ for both criteria by admissibility and the upper bound.

At the last date $t=T_k-d_i-1$ of rule $k$ for finite $d_i$, every shortest path from $i$ to $B$ uses rule $k$ at every step through the loss date $T_k-1$, since remaining distances decrease by one. All terms contributing to $(Q_k^{d_i}\ell_k)_i$ are of this form. Thus $u(i)-W_t(i)\ge m_k$. Starting one date later precludes loss before $T_k$, and \eqref{tail} gives strictly smaller deficit. At infinite distance both deficits vanish. At a state with no switch the difference $(W_t-W_{t+1})(i)$ equals $R_t(i,\cdot)(W_{t+1}-W_{t+2})$. Hence $\norm{(W_t-W_{t+1})^+}\le\norm{(W_{t+1}-W_{t+2})^+}$, and these norms tend to zero. This proves \eqref{order}.

\section{A fixed number of real variables}\label{sc5}
We use fixed-variable quantifier elimination over the reals \cite[Part~III]{Ren} and polynomial-time univariate real root isolation \cite[pp.~351--401]{BPR}. We spell out the uniformity needed here.

\textbf{Selection fact.} For a nonempty bounded set in a fixed-dimensional cube defined by a first-order formula with a fixed total number of variables (counting bound variables after renaming) and dense integer input, one deterministic point can be returned in polynomial bit time. Here $F$ denotes formula bit length. Nonzero output coordinates have magnitude at least $2^{-\mathrm{poly}(F)}$ for input length $F$.

\pf Project on the first coordinate. If its infimum is attained take it. Otherwise the projection contains an interval immediately to its right by semialgebraicity. Take the midpoint between the infimum and the supremum of the right endpoints of all such intervals. Continue in that fiber. Infima, interval containment and this rule have first-order definitions using a bounded number of copies of the original formula, since the dimension is fixed. Thus each selected coordinate is uniquely specified. Eliminate all other variables. The singleton must be a root of a nonzero polynomial in the result, since otherwise all signs are locally constant. Isolate the roots of the product of the nonzero nonconstant polynomials and identify the selected root by a formula test on its interval. Degrees and coefficient bit lengths are polynomial by fixed-variable elimination. The reciprocal root bound after removing powers of the variable gives the claim.\qed

\textbf{Preprocessing.} Enumerate patterns $(E,B)$ in fixed order. Test for a tuple $(u,r,P,M)$ as in Section~\ref{sc2} by the formula
\[
 \forall z>0\ \exists x,v,b,H,J:\quad
 0<x<\min(z,1),\quad
 \|(v,b,H,J)-(u,r,P,M)\|_{\max}<z,
\]
where the existential clause also imposes the discounted conditions, $J=xI+(1-x)JH$, and the prescribed patterns of $H$ and $u-Hu$. To define $v$, require each component to bound every corresponding Bellman expression above and require an admissible expression within every positive tolerance of that bound. No maximizer is assumed. The tuple exists for some pattern by Section~\ref{sc2}. Take the first feasible pattern and use the selection fact for its tuple. Compute $C$ by exact positivity tests. This is polynomial time for fixed $d$. All selected constants may be reintroduced by their unique defining formulas. Their definitions are fixed before any block is computed.

\textbf{A block from one integer.} Given $b_k$, impose \eqref{test}, $0<x\le2^{-b_k}$, the resolvent equation, admissibility and the fixed patterns for $H$ and $Q$. Impose equality of the two rules off $C$ and the replacement tolerances on $C$. Include a variable for $m_k$ using the finite minimum above. All exponents $d_i$ in this formula are bounded by $d-1$. Absolute values and finite minima are first-order. These conditions are feasible by Section~\ref{sc3}. Choose one point by the selection fact, in a fixed coordinate order.

For a fixed polynomial $F_d$, both $x_k$ and $m_k$ are at least $2^{-F_d(L+b_k)}$. Thus $h_k$ and $b_{k+1}$ are polynomially bounded in $L+b_k$. Exact comparisons with dyadics compute $h_k$. Comparisons can equivalently be posed by adjoining one inequality to the defining formula. Binary search up to $2^{h_k}$ computes $\lfloor1/x_k\rfloor$ including equality cases. No algebraic number from block $k$ is passed to the next selection. All computations for one block take polynomial time in $L+b_k$.

\textbf{Random access.} To answer the action query find the first $k$ with $T_k>t+s_i$. Every earlier block has $2^{b_j}\le N_j\le t+D$. Thus all earlier inputs are logarithmically bounded in $t+D+2$, and there are at most $O(1+\log(t+D+2))$ of them. The last input is either $a+2$ or the output of one polynomially bounded step on such an earlier input. This proves the second assertion without iterating a polynomial bound a logarithmic number of times.

\section{Evaluating the continuation payoff}\label{sc6}
Let $j$ be the first calendar block with $T_j>t$. Compute through $j$ and take the first $k\ge j$ with $b_k\ge p+2$. If $k=j$ use $u$. Otherwise set $H_*=T_{k-1}-t$ and use
\[
 Y=R_t R_{t+1}\cdots R_{T_{k-1}-1}u .
\]
Since stochastic matrices contract the sup norm, \eqref{error} gives $\norm{Y-W_t}\le 2^{-p}/3$, also for the empty product. Earlier blocks before $j$ have $N_l\le t$. For $j\le l<k$ their inputs satisfy $b_l<p+2$. Thus every block through $k$ is obtained from a small input or one further polynomial step. Block $k$ is needed for the mixed dates just before $T_{k-1}$. The number of blocks and the bit length of $H_*$ are polynomial in $L+a+p+\log(t+2)$.

\textbf{Rounding proof.} Represent homogeneous stretches by binary powering and the at most $D$ mixed dates per block by individual matrices. Use the maximum absolute row sum norm. Round all input matrices and every product down entrywise to a dyadic grid of mesh $2^{-w}$, keeping exact grid points. The rounded matrices are nonnegative and substochastic. For substochastic factors, product error is at most the sum of the factor errors plus $d2^{-w}$ for a fresh rounding. Unfolding repeated squaring as a tree, a product of length $H_*\ge1$ has $H_*$ leaves and $H_*-1$ internal nodes, even when subexpressions are shared. Its error is bounded by $(2H_*-1)d2^{-w}$. For $w=p+\lceil\log_2(12d(H_*+1))\rceil$, rounding $u$ down as well and performing the final matrix-vector product exactly leaves total error below $2^{-p}$. For the empty product take $H_*=0$. Algebraic floors use exact comparisons. The actual computation shares powers and uses only polynomially many operations on polynomially many bits. This proves the query bounds of Theorem~\ref{t1}. The rate is proved in Section~\ref{sc10}.\qed

\section{Measurable selection and its boundary}\label{sc7}
For analytic graphs use Jankov--von Neumann uniformization \cite[Section~18]{Kech} on each graph intersected with each member of a countable open basis in pair space. The projected domains are analytic. Fill missing choices with a selector from the full graph. This gives universally measurable dense lists. For Borel graphs with $\sigma$-compact sections the same construction is Borel by Arsenin--Kunugui \cite[Section~18]{Kech}, since intersecting each compact piece with an open set gives a countable union of compact sets.

Given dense lists, the remainder of the construction is a Borel function of their entries and the tolerance. For discounts $1/n$, $n\ge2$, take countable suprema over the lists in contraction iteration, starting at zero. Continuity in the pair makes these the true suprema. Choose the first index with residual below $1/n^2$ in each row. Form the resolvents. In the compact cube of simultaneous tuples, subdivide into finitely many closed dyadic subcubes at each step, always taking the first child containing infinitely many terms. The test is a countable intersection of countable unions. The nested cubes give a Borel limit. Select increasing indices in them, then retain the first pattern occurring infinitely often relative to the resulting $u$.

Take the least nonnegative $a$ with $2^{-a}\le\varepsilon$. For each block use the first qualifying term of the retained sequence for \eqref{test} with $x\le c$, and the first later qualifying term for the replacement rows. The remaining choices are finite calculations and countable first-success searches. For a prescribed date only a finite, measurably determined prefix is needed. This defines a Borel map on the full space of lists, as each list itself defines a countable menu. Lifting the lists to the product with tolerance, time and state preserves universal measurability by pushing each test probability to its parameter marginal. Composition with the Borel map proves the claim, with Borel output for Borel lists. In particular no composition of arbitrary projections of universally measurable sets is required. Sections~\ref{sc2}--\ref{sc4} prove Theorem~\ref{t2}.\qed

\textbf{Why Borel graphs alone do not suffice.} Take a Borel set $F\subset[0,1]\times[3/4,1]$ with analytic non-Borel projection $A$, available by the projection characterization of analytic sets \cite[Section~14]{Kech}. From a decision state choose success probability zero or any $p$ with $(\theta,p)\in F$. Move immediately to absorbing success or failure, paying one only in success. The menu graph is Borel. For error $1/4$ a Borel first rule would have to choose positive probability precisely on $A$, a contradiction. This example concerns uniform selection in the parameter.

\textbf{An infinite-state application.} Let the state space be a disjoint union of finite fibers $\{(\theta,i):1\le i\le d(\theta)\}$ with Borel finite size function $d(\theta)$, no transitions between fibers and pair menus satisfying the hypotheses on each size stratum. Pasting over the countably many sizes yields a single measurable policy with the same conclusions at every state. The bound by tolerance holds uniformly over states. Convergence of the restart values is asserted fiber by fiber. For example, the state may record an observed real parameter that determines the available bets permanently.

The dense lists are a form of Castaing representation \cite{Sri}. Actual membership matters here. A dense list drawn only from a closure could use an unavailable transition row. The next proposition gives a test for the list hypothesis without assuming closedness.

\section{A converse for families of labelled actions}\label{sc8}
Suppose $A(\theta)$ is a nonempty set of labels in a fixed Polish space $Y$. Decisions now return labels. Say that a test uses one decision, after which play is absorbed at success or failure. The conditional success probability is a continuous function $\phi:Y\to[0,1]$, and the reward is the indicator of success at every subsequent date.

\begin{proposition}\label{t3} The following properties of the family are equivalent.
\begin{enumerate}
\item There are countably many Borel selectors dense in every section.
\item For each continuous test there is a Borel $1/4$-optimal choice for all parameters.
\item All finite-state models using these labels at each state, with reward-transition pairs Borel in $(\theta,y)$ and continuous in $y$ for fixed $\theta$, admit jointly Borel label policies satisfying \eqref{path}--\eqref{order}.
\end{enumerate}

\end{proposition}
\pf For (1) implies (3), map the lists to action pairs. They are dense in each image by continuity. The proof of Theorem~\ref{t2} always uses actual list entries, including the replacement rows. Retain their indices to return the corresponding labels. Property (3) implies (2) using three states, with the transitions at the two absorbing states independent of the label.

For (2) implies (1), choose a compatible metric and countably many centers dense in $Y$. For each center and positive rational radius $r$, use a test equal to one out to radius $r/2$, decreasing linearly to zero at radius $r$ and zero beyond. Collect one Borel selector per test. Every open set meeting a section contains such a ball with its inner half meeting that section. The corresponding choice has success probability at least $3/4$, hence belongs to the open set. This proves density.\qed

The universal quantifier over tests is essential. Constant payoffs in a single model may require only one Borel selector. For instance, add an always available isolated label to the sections of the preceding non-Borel projection example. The isolated label suffices for constant payoffs, but the existence of a dense Borel list would make the projection Borel by a countable union.

\section{Scope and priority}\label{sc9}
Bierth \cite{Bierth} and Feinberg and Park \cite{FP} already give coincident average criteria for near-optimal policies, implying almost sure reward convergence. See also \cite[Section~8]{Long}. Hill and van der Wal \cite{HW} introduced the stronger continuation comparison. We use the finite-state average-reward argument in \cite{Long}. Yu \cite{Yu} treats universal measurability for much more general state spaces. Here we require both monotone improvement and convergence under one selected Markov policy.

Fixed-state algebraic value algorithms for stochastic games \cite{Han}, definable game values \cite{BGV}, and efficient optimization for implicitly described polyhedral actions \cite[arXiv v2, Theorem~3]{Fer} precede this work. Our computational assertion concerns access to a particular nonstationary policy for possibly nonclosed menus, including evaluation of its expected limiting payoff. It is not a claim of priority for algebraic value computation. For example, at one state with deterministic return and rewards in $(0,1)$, every stationary deterministic policy has constant continuation deficit, while the policy constructed here has deficit tending to zero.

\section{An effective rate in the restart date}\label{sc10}
A refinement of Section~\ref{sc5} prevents a large loss in the exponent. Run the coordinate selection formulas for $x$ and $m$ with $c$ left as a free real parameter. Their definitions use the same coordinate order and unique choices as before. Elimination now gives two quantifier-free formulas in $(c,y)$ of polynomial size. Clear rational denominators. Let $A\ge1$ bound both coefficient bit lengths and total degrees of all atomic polynomials in these formulas. It can be read from the output and is polynomial in $L$.

At $c=2^{-b}$ clear denominators by $2^{Ab}$. Each coefficient in $y$ has absolute value at most $(A+1)2^{A(1+b)}$. Specializations that vanish identically may be discarded when finding roots (their signs are constant). Since the selected fiber is a singleton, at least one remaining polynomial vanishes at it. Removing any power of $y$, its nonzero integer constant has magnitude at least one. The reciprocal Cauchy bound therefore gives
\[
 h_k\le A(1+b_k)+\lceil\log_2(A+1)\rceil+2
 \le (3A+3)b_k .
\]
Write $F=3A+3$. If $t$ lies in calendar block $k$, then
\[
 t+1\le T_k\le k(2^{F b_k}+D)
 \le 2^{(F+1+\lceil\log_2(D+1)\rceil)b_k},
\]
since $k\le b_k$. This proves the stated rate with $B_*=F+1+\lceil\log_2(D+1)\rceil$ by \eqref{error}. It also supplies a simple alternative truncation rule for the payoff query. For instance, taking $s=\max(t,2^{B_*(p+2)})$ and replacing $W_s$ by $V$ introduces error at most $2^{-p}/3$. The bit length of $s$ is polynomial in the query length including the precision budget. The exponent need not be sharp.

\textbf{Encoding matters.} With sparse binary exponents even a single-state menu can force $g^{2^n}=1/2$. Its unique reward has algebraic degree $2^n$ by Eisenstein applied to the reciprocal. Thus the dense polynomial output convention alone can prevent a polynomial bound for sparse inputs. Likewise an exact action need not be rational. The evaluation algorithm rounds transition matrices only for the numerical payoff query. Rounding an action before play could violate its menu or change its support.


\begin{thebibliography}{99}
\small\raggedright
\bibitem{Bierth} K.-J. Bierth. \href{https://doi.org/10.1016/0304-4149(87)90055-X}{An expected average reward criterion}. \emph{Stochastic Processes and their Applications} \textbf{26} (1987), 123--140.
\bibitem{FP} E. A. Feinberg and H. Park. \href{https://doi.org/10.1016/0304-4149(94)90116-3}{Finite state Markov decision models with average reward criteria}. \emph{Stochastic Processes and their Applications} \textbf{49} (1994), 159--177.
\bibitem{Hill} T. P. Hill. \href{https://doi.org/10.15517/rmta.v6i2.173}{Goal problems in gambling theory}. \emph{Revista de Matemática: Teoría y Aplicaciones} \textbf{6}(2) (1999), 125--144, Sections 4--5.
\bibitem{HW} T. P. Hill and J. van der Wal. \href{https://doi.org/10.1287/moor.12.3.463}{Monotonically improving limit-optimal strategies in finite-state decision processes}. \emph{Mathematics of Operations Research} \textbf{12} (1987), 463--473.
\bibitem{Long} C. D. Long. Almost sure convergence under monotonically improving Markov policies. \href{https://hexagonmath.org/abs/2612.07086v1}{Hexagon 2612.07086v1} (2026), Sections 3--6.
\bibitem{BPR} S. Basu, R. Pollack and M.-F. Roy. \href{https://doi.org/10.1007/3-540-33099-2}{\emph{Algorithms in Real Algebraic Geometry}}, 2nd ed., Springer, 2006.
\bibitem{Ren} J. Renegar. On the computational complexity and geometry of the first-order theory of the reals, Parts I--III. \emph{Journal of Symbolic Computation} \textbf{13} (1992), \href{https://doi.org/10.1016/S0747-7171(10)80003-3}{255--299}, \href{https://doi.org/10.1016/S0747-7171(10)80004-5}{301--327}, \href{https://doi.org/10.1016/S0747-7171(10)80005-7}{329--352}.
\bibitem{Kech} A. S. Kechris. \href{https://doi.org/10.1007/978-1-4612-4190-4}{\emph{Classical Descriptive Set Theory}}. Springer, 1995, Sections 14, 18.
\bibitem{Yu} H. Yu. \href{https://arxiv.org/abs/2104.00181v1}{Average-cost optimality results for Borel-space Markov decision processes with universally measurable policies}. arXiv:2104.00181v1 (2021).
\bibitem{Han} K. A. Hansen, M. Kouck\'y, N. Lauritzen, P. B. Miltersen and E. Tsigaridas. \href{https://arxiv.org/abs/1202.3898v1}{Exact algorithms for solving stochastic games}. \href{https://doi.org/10.1145/1993636.1993665}{Proc. 43rd Annual ACM Symposium on Theory of Computing (STOC 2011), 205--214}. arXiv:1202.3898v1.
\bibitem{BGV} J. Bolte, S. Gaubert and G. Vigeral. \href{https://arxiv.org/abs/1301.1967v2}{Definable zero-sum stochastic games}. \href{https://doi.org/10.1287/moor.2014.0666}{Math. Oper. Res. \textbf{40} (2015), 171--191}. arXiv:1301.1967v2.
\bibitem{Fer} O. Fercoq, M. Akian, M. Bouhtou and S. Gaubert. \href{https://arxiv.org/abs/1011.2348v2}{Ergodic control and polyhedral approaches to PageRank optimization}. \href{https://doi.org/10.1109/tac.2012.2226103}{IEEE Trans. Automat. Control \textbf{58} (2013), 134--148}. arXiv:1011.2348v2.
\bibitem{Sri} S. M. Srivastava. \href{https://doi.org/10.1007/b98956}{\emph{A Course on Borel Sets}}. Springer, 1998, Chapter 5.
\end{thebibliography}
\end{document}